\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Combinatorial Maps, Rotation Systems, and Euler's Formula in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PlanarEuler.lean}, namespace \texttt{PlanarEuler}, 3{,}249 lines, 144{,}918 bytes) of the theory of combinatorial maps (rotation systems), orientable genus, and Euler's formula. Built solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---the development establishes: (i)~finite summation, counting, bijection invariance, and a self-contained pigeonhole principle on $\mathrm{Fin}\,n$; (ii)~canonical-representative class counting for boolean equivalence relations, including exact merge identities (\texttt{numClasses\_mergeRel\_same}, \texttt{numClasses\_mergeRel\_diff}); (iii)~finite permutations, orbit lengths, cycle counting, and the master transposition-cycle theorem (\texttt{numCycles\_comp\_swap}) stating that pre-composing any permutation with a transposition splits a shared cycle or merges two distinct cycles; (iv)~involution maps allowing unpaired half-edges (preserving the ambient dart count~$n$ under edge deletion), a computable BFS connectivity relation proven equivalent to inductive reachability (\texttt{reachK\_iff\_MapReach}), the bridge-face lemma (\texttt{InvMap.bridge\_implies\_same\_face}), and the full orientable genus theorem $V + F + 2g = E + 2C$ (\texttt{InvMap.euler\_genus}, \texttt{InvMap.euler\_formula\_genus}), together with Euler's inequality, evenness of the Euler defect, and exact edge-deletion genus classification (bridges, planar cycle edges, and handle edges); (v)~combinatorial maps with fixed-point-free edge involutions, vertex and face handshaking lemmas, Euler's formula $V + F = E + 2$ for connected planar maps, combinatorial duality preserving genus and planarity (\texttt{CombMap.dual\_genus}), and a connected tree criterion; (vi)~face-length and genus edge bounds $(k-2)E + 2k \le kV + 2kg$, yielding $E \le 3V - 6$, $E \le 2V - 4$, $3E \le 5V - 10$, existence of a vertex of degree at most~$5$ in planar maps, and universal rotation-system non-planarity proofs for both $K_5$ and $K_{3,3}$ quantifying over all vertex-respecting rotation permutations (\texttt{k5\_no\_planar\_rotation}, \texttt{k33\_no\_planar\_rotation}); and (vii)~seven machine-checked concrete maps ($K_2$, single loop, tetrahedron $K_4$, torus bouquet, disconnected $K_2 \sqcup K_2$, and genus-$1$ embeddings of $K_5$ and $K_{3,3}$ certifying tightness). The file compiles under Lean~4.37.1 with exit code~0, zero errors, and zero warnings; all 30 audited declarations in \texttt{anc/verification.log} depend solely on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}


\section{Introduction}
A rotation system---or combinatorial map---encodes a cellular embedding of a finite graph (allowing loops and parallel edges) into a closed orientable surface purely by finite combinatorics: a finite set of half-edges (darts) together with a vertex-rotation permutation~$\sigma$ and a fixed-point-free edge-pairing involution~$\alpha$ \cite{edmonds1960,mohar2001}. Face boundaries arise automatically as the disjoint cycles of $\varphi = \sigma \circ \alpha$, avoiding any appeal to Jordan curve arguments or continuous surface topology.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PlanarEuler.lean}, namespace \texttt{PlanarEuler}, 3{,}249 lines, 144{,}918 bytes) verified directly by the Lean~4.37.1 kernel \cite{moura2021}. Every proof avoids Mathlib, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, and custom axioms. Rather than defining genus as an unverified difference or restricting to planar drawings, the formalization proves by edge-deletion induction on involution maps that $V + F + 2g = E + 2C$ holds for some $g \in \mathbb{N}$ on every map, immediately yielding Euler's inequality, parity, duality invariance, classic planar bounds, and universal non-planarity of $K_5$ and $K_{3,3}$ paired with explicit genus-$1$ embeddings. The verbatim \texttt{\#print axioms} audit of 30 key declarations is provided in \texttt{anc/verification.log}.

\section{Finite Combinatorics, Equivalence Classes, and Cycle Counting}
\label{sec:prelim}

Because Lean's core library provides no Mathlib \texttt{Finset} or \texttt{Equiv.Perm} API, Sections~1--3 of \texttt{PlanarEuler.lean} build the needed discrete infrastructure from scratch over $\mathrm{Fin}\,n$:

\begin{itemize}
\item \textbf{Finite sums, counts, and pigeonhole.} We define recursive prefix sums \texttt{sumFin}, boolean counts \texttt{countFin}, and bounded quantifiers \texttt{existsFin}, \texttt{allFin}, proving extensionality, additivity, double-sum commutation (\texttt{sumFin\_comm}), transposition invariance (\texttt{sumFin\_comp\_swap}), bijection invariance (\texttt{sumFin\_comp\_bij}, \texttt{countFin\_comp\_bij}), disjoint-union additivity (\texttt{countFin\_or\_of\_disjoint}), and single-element update identities (\texttt{countFin\_sub\_single}, \texttt{countFin\_add\_single}). We prove the pigeonhole principle \texttt{not\_injective\_fin\_succ} ($\forall n,\, f : \mathrm{Fin}\,(n+1) \to \mathrm{Fin}\,n$ is not injective) by induction on~$n$, obtaining \texttt{inj\_le\_countFin} and \texttt{exists\_dup\_in\_subset}.
\item \textbf{Equivalence-class counting.} A structure \texttt{EquivRel n} bundles a boolean equivalence relation on $\mathrm{Fin}\,n$. Each class has a unique minimum canonical representative (\texttt{isRep}, \texttt{exists\_unique\_rep}), defining $\mathrm{numClasses}\,R = \mathrm{countFin}\,n\,(\mathrm{isRep}\,R)$ and class size \texttt{classSize}. Double counting yields the partition identity $\sum_{r\text{ rep}} \mathrm{classSize}\,R\,r = n$ (\texttt{sum\_classSize\_eq\_n}) and bijection invariance (\texttt{numClasses\_comp\_bij}). For any two elements $a, b \in \mathrm{Fin}\,n$, \texttt{mergeRel R a b} forms the smallest equivalence relation extending~$R$ with $a \sim b$, satisfying exact class-count transitions:
\[
R.\mathrm{rel}\,a\,b = \mathrm{true} \implies \mathrm{numClasses}\,(\mathrm{mergeRel}\,R\,a\,b) = \mathrm{numClasses}\,R,
\]
\[
R.\mathrm{rel}\,a\,b = \mathrm{false} \implies \mathrm{numClasses}\,(\mathrm{mergeRel}\,R\,a\,b) + 1 = \mathrm{numClasses}\,R.
\]
\item \textbf{Permutations and transposition-cycle theorem.} A structure \texttt{FinPerm n} stores a bijection $f$ and explicit inverse $\mathrm{inv}$ on $\mathrm{Fin}\,n$, with composition \texttt{FinPerm.comp} and transposition pre-composition \texttt{FinPerm.compSwap P a b} sending $x \mapsto P.f(\mathrm{swapFin}\,a\,b\,x)$. Using \texttt{not\_injective\_fin\_succ}, every orbit returns within~$n$ steps (\texttt{exists\_pos\_return}), making same-orbit reachability computable (\texttt{sameOrbitBool}) and inducing \texttt{orbitRel P}, \texttt{orbitLen P d}, and \texttt{numCycles P}. We prove the fixed-point characterization \texttt{orbitLen\_eq\_one\_iff}, minimal-period equality \texttt{orbitLen\_eq\_min\_period}, the orbit-sum identity \texttt{sum\_orbitLen\_eq\_n}, and the involution identity \texttt{two\_mul\_numCycles\_fpf\_invol} ($2\,\mathrm{numCycles}\,P = n$ for any fixed-point-free involution).
\end{itemize}

\begin{theorem}[Master Transposition-Cycle Theorem, \texttt{numCycles\_comp\_swap}]
For any permutation $P$ on $\mathrm{Fin}\,n$ and distinct elements $a \ne b$:
\begin{enumerate}
\item If $a$ and $b$ lie in the same cycle of~$P$, then $\mathrm{numCycles}\,(P.\mathrm{compSwap}\,a\,b) = \mathrm{numCycles}\,P + 1$.
\item If $a$ and $b$ lie in different cycles of~$P$, then $\mathrm{numCycles}\,(P.\mathrm{compSwap}\,a\,b) + 1 = \mathrm{numCycles}\,P$.
\end{enumerate}
\end{theorem}
\begin{proof}
In the merge case~(2), we show that the orbit relation of $Q = P.\mathrm{compSwap}\,a\,b$ coincides pointwise with $\mathrm{mergeRel}\,(\mathrm{orbitRel}\,P)\,a\,b$: following $Q$ from~$a$ traces the cycle of~$b$ under~$P$ until returning to~$b$, proving $a \sim_Q b$, and every $P$-step then factors through~$Q$-steps. Applying \texttt{numClasses\_mergeRel\_diff} yields $\mathrm{numCycles}\,Q + 1 = \mathrm{numCycles}\,P$. In the split case~(1), letting $k$ be the least positive hit $\mathrm{iter}\,P.f\,k\,a = b$ and $m$ the minimal positive period of~$a$, the arc $S = \{\mathrm{iter}\,P.f\,t\,a : k < t \le m\}$ is closed under $Q.f$, contains~$a$, and excludes~$b$, so $a$ and $b$ lie in different cycles of~$Q$. Applying case~(2) to~$Q$ and noting $Q.\mathrm{compSwap}\,a\,b$ agrees pointwise with~$P$ finishes the proof.
\end{proof}

\section{Involution Maps, Edge Deletion, and the Orientable Genus Theorem}
\label{sec:euler}

To perform edge-deletion induction without changing the ambient index type $\mathrm{Fin}\,n$, we introduce \emph{involution maps}, which permit fixed points of the edge involution~$\alpha$ representing unpaired half-edges.

\begin{definition}[Involution Map and Combinatorial Map]
An \emph{involution map} (\texttt{InvMap n}) consists of two permutations $\sigma, \alpha : \mathrm{FinPerm}\,n$ such that $\alpha(\alpha(x)) = x$ for all $x \in \mathrm{Fin}\,n$. Its \emph{face permutation} is $\varphi = \sigma \circ \alpha$. We define:
\[
V = \mathrm{numCycles}\,\sigma,\quad
F = \mathrm{numCycles}\,\varphi,\quad
E = \mathrm{countFin}\,n\,(\lambda d.\, d.\mathrm{val} < (\alpha(d)).\mathrm{val}).
\]
A \emph{combinatorial map} (\texttt{CombMap n}) is an \texttt{InvMap n} whose edge involution~$\alpha$ is fixed-point-free ($\forall d,\, \alpha(d) \ne d$).
\end{definition}

For any involution map, bijection invariance along~$\alpha$ yields $2E = \mathrm{countFin}\,n\,(\lambda d.\, \alpha(d) \ne d)$ (\texttt{InvMap.two\_mul\_numEdges\_eq\_nonfixed}). Connectivity is defined inductively by \texttt{MapReach M x y} (reflexive-transitive closure of steps $\sigma.f$ and $\alpha.f$; symmetry holds because $\sigma$ has finite order and $\alpha$ is an involution) and proved equivalent to an $n$-step computable BFS predicate \texttt{reachK M x n y} (\texttt{reachK\_iff\_MapReach}) via the pigeonhole-style stalling lemma \texttt{exists\_reachK\_stalled}. This gives a computable equivalence relation \texttt{compRel M} and component count $C = \mathrm{numClasses}\,(\mathrm{compRel}\,M)$. A map is connected (\texttt{InvMap.IsConnected}) if $C = 1$.

For any dart $d \in \mathrm{Fin}\,n$, \texttt{InvMap.deleteEdge M d} replaces $\alpha$ by $\alpha' = \alpha \circ (d\;\alpha(d))$ while leaving $\sigma$ unchanged. When $\alpha(d) \ne d$, the edge $\{d, \alpha(d)\}$ dissolves into two fixed points of~$\alpha'$, yielding four exact structural identities:
\begin{align*}
V(M') &= V(M), &
E(M') + 1 &= E(M), \\
\varphi(M') &= \varphi(M).\mathrm{compSwap}\,d\,\alpha(d), &
\mathrm{compRel}\,M &= \mathrm{mergeRel}\,(\mathrm{compRel}\,M')\,d\,\alpha(d).
\end{align*}

\begin{lemma}[Bridge-Face Lemma, \texttt{InvMap.bridge\_implies\_same\_face}]
If deleting edge $\{d, \alpha(d)\}$ disconnects~$d$ from~$d' = \alpha(d)$ in~$M'$, then $d$ and $d'$ lie in the same face cycle of~$\varphi = \sigma \circ \alpha$.
\end{lemma}
\begin{proof}
Let $K$ be the connected component of~$d$ in~$M'$. By assumption $d' \notin K$. The map $\varphi$ sends $d'$ to $\sigma(\alpha(d')) = \sigma(d) \in K$, and for every $x \in K \setminus \{d\}$ we have $x \ne d'$, so $\alpha(x) = \alpha'(x) \in K$ and hence $\varphi(x) = \sigma(\alpha'(x)) \in K$. Since $\varphi$ has finite order, some positive iterate of~$d'$ returns to $d' \notin K$. Considering the trajectory up to return, the first step exiting~$K$ must occur at $x = d$, so $\varphi^j(d') = d$ for some $j \ge 1$.
\end{proof}

\begin{theorem}[Orientable Genus and Euler's Formula, \texttt{InvMap.euler\_genus}]
For every involution map $M$ on $\mathrm{Fin}\,n$, there exists $g \in \mathbb{N}$ such that
\[
V + F + 2g = E + 2C.
\]
Consequently:
\begin{enumerate}
\item (\texttt{InvMap.euler\_le}) $V + F \le E + 2C$.
\item (\texttt{InvMap.euler\_defect\_even}) $(E + 2C - V - F) \bmod 2 = 0$.
\item (\texttt{InvMap.euler\_formula\_genus}) Defining $g(M) = (E + 2C - V - F)/2$, we have $V + F + 2g(M) = E + 2C$, and $M$ is planar ($g(M) = 0$) iff $V + F = E + 2C$ (\texttt{InvMap.isPlanar\_iff}).
\item (\emph{Edge-deletion genus classification.}) Deleting a non-fixed edge $\{d, \alpha(d)\}$ preserves genus for a bridge (\texttt{InvMap.deleteEdge\_bridge\_genus}, $\Delta C = +1, \Delta F = +1$) and for a non-bridge whose sides lie in distinct faces (\texttt{InvMap.deleteEdge\_cycle\_planar\_genus}, $\Delta C = 0, \Delta F = -1$), and decreases genus by~$1$ for a non-bridge whose sides lie in the same face (\texttt{InvMap.deleteEdge\_handle\_genus}, $\Delta C = 0, \Delta F = +1$).
\end{enumerate}
\end{theorem}
\begin{proof}
By induction on $E$. If $E = 0$, then $\alpha = \mathrm{id}$, so $\varphi = \sigma$, $F = V$, and $C = V$ (\texttt{InvMap.zero\_edges\_stats}), giving $g = 0$. If $E = e + 1$, pick a dart~$d$ with $d.\mathrm{val} < (\alpha(d)).\mathrm{val}$ and let $M' = M.\mathrm{deleteEdge}\,d$. The inductive hypothesis yields $g'$ with $V' + F' + 2g' = E' + 2C'$, where $V' = V$ and $E' = E - 1$. By \texttt{numCycles\_comp\_swap} and \texttt{deleteEdge\_compRel\_eq}, there are three realizable cases (the bridge / distinct-face case is ruled out by \texttt{bridge\_implies\_same\_face}):
\begin{itemize}
\item Bridge ($C' = C + 1$, $F' = F + 1$): take $g = g'$.
\item Non-bridge, distinct faces ($C' = C$, $F' = F - 1$): take $g = g'$.
\item Non-bridge, same face ($C' = C$, $F' = F + 1$): take $g = g' + 1$.
\end{itemize}
In all cases $V + F + 2g = E + 2C$. Uniqueness of~$g$ immediately yields~(1)--(4).
\end{proof}

\section{Combinatorial Maps, Duality, Planar Bounds, and Non-Planarity}
\label{sec:planar}

Specializing to combinatorial maps (\texttt{CombMap n}, where $\alpha$ is fixed-point-free), we obtain $2E = n$ (\texttt{CombMap.two\_mul\_numEdges}) and $E = \mathrm{numCycles}\,\alpha$ (\texttt{CombMap.numEdges\_eq\_numCycles\_alpha}). Combining with \texttt{sum\_orbitLen\_eq\_n} gives both handshaking lemmas:
\[
\sum_{r\text{ rep of }\sigma} \mathrm{orbitLen}\,\sigma\,r = 2E
\quad\text{and}\quad
\sum_{r\text{ rep of }\varphi} \mathrm{orbitLen}\,\varphi\,r = 2E
\]
(\texttt{CombMap.vertex\_handshaking}, \texttt{CombMap.face\_handshaking}). For connected maps ($C = 1$), Euler's formula becomes $V + F + 2g = E + 2$ (\texttt{CombMap.euler\_genus\_connected}), specializing to $V + F = E + 2$ for planar connected maps (\texttt{CombMap.euler\_formula\_planar\_connected}). Any connected map with $E + 1 = V$ is planar and has $F = 1$ (\texttt{CombMap.tree\_implies\_planar\_one\_face}).

The \emph{combinatorial dual} \texttt{CombMap.dual M} sets $\sigma^* = \varphi$ and $\alpha^* = \alpha$. Since $\alpha$ is an involution, $\varphi^* = \varphi \circ \alpha = \sigma \circ \alpha^2 = \sigma$, so $V^* = F$, $F^* = V$, $E^* = E$, and $C^* = C$ (\texttt{CombMap.dual\_compRel\_eq}). Consequently duality preserves both genus and planarity (\texttt{CombMap.dual\_genus}, \texttt{CombMap.dual\_isPlanar\_iff}).

Writing \texttt{MinFaceLen M k} when every face cycle has length at least~$k$, face handshaking gives $kF \le 2E$ (\texttt{CombMap.face\_len\_mul\_F\_le\_two\_E}). Substituting into $V + F + 2g = E + 2$ yields the general genus edge bound (\texttt{CombMap.genus\_edge\_bound}):
\[
(k - 2)E + 2k \le kV + 2kg \qquad (k \ge 2,\; C = 1).
\]
For connected planar maps ($g = 0$), this immediately implies:
\begin{itemize}
\item $E + 6 \le 3V$ for $\mathrm{MinFaceLen}\,M\,3$ (\texttt{CombMap.planar\_edge\_le\_3v\_sub\_6});
\item $E + 4 \le 2V$ for $\mathrm{MinFaceLen}\,M\,4$ (\texttt{CombMap.planar\_edge\_le\_2v\_sub\_4});
\item $3E + 10 \le 5V$ for $\mathrm{MinFaceLen}\,M\,5$ (\texttt{CombMap.planar\_edge\_bound\_girth5});
\item existence of a dart~$d$ with $\mathrm{orbitLen}\,\sigma\,d \le 5$ when $n > 0$ and $\mathrm{MinFaceLen}\,M\,3$ (\texttt{CombMap.planar\_exists\_deg\_le\_5}), since $\forall d,\,\mathrm{deg}(d) \ge 6$ would yield $6V \le 2E$, contradicting $E + 6 \le 3V$.
\end{itemize}

We further define \texttt{CombMap.IsSimple} (no self-loops and no parallel edges) and \texttt{CombMap.IsBipartite} (a $2$-coloring constant on $\sigma$-steps and inverted on $\alpha$-steps), proving:
\begin{itemize}
\item Every simple map with minimum degree $\ge 2$ satisfies $\mathrm{MinFaceLen}\,M\,3$ (\texttt{CombMap.simple\_minDeg2\_minFaceLen\_three}).
\item Every bipartite map has even face lengths (\texttt{CombMap.bipartite\_face\_even}), so every simple bipartite map with minimum degree $\ge 2$ satisfies $\mathrm{MinFaceLen}\,M\,4$ (\texttt{CombMap.simple\_bipartite\_minFaceLen\_four}).
\end{itemize}

Fixing the canonical edge-pairing involutions \texttt{k5Alpha} on $\mathrm{Fin}\,20$ ($d = 4u + j$ encodes edge $u \to (u + j + 1) \bmod 5$) and \texttt{k33Alpha} on $\mathrm{Fin}\,18$ ($d = 3v + j$ connects $\{0,1,2\}$ with $\{3,4,5\}$), we establish universal rotation-system non-planarity:

\begin{theorem}[Universal Non-Planarity of $K_5$ and $K_{3,3}$]
\begin{enumerate}
\item (\texttt{k5\_no\_planar\_rotation}) For every permutation $\sigma : \mathrm{FinPerm}\,20$ whose orbits are precisely the vertex fibers $\{d : d / 4 = u\}$, the induced combinatorial map $M$ satisfies $1 \le M.\mathrm{genus}$ and $\neg M.\mathrm{IsPlanar}$.
\item (\texttt{k33\_no\_planar\_rotation}) For every permutation $\sigma : \mathrm{FinPerm}\,18$ whose orbits are precisely the vertex fibers $\{d : d / 3 = v\}$, the induced combinatorial map $M$ satisfies $1 \le M.\mathrm{genus}$ and $\neg M.\mathrm{IsPlanar}$.
\end{enumerate}
\end{theorem}

\section{Concrete Maps and Tightness Witnesses}
\label{sec:examples}

Section~7 of \texttt{PlanarEuler.lean} certifies seven explicit combinatorial maps via a uniform label-and-reachability-bound lemma (\texttt{numCycles\_eq\_of\_label\_bound}), avoiding \texttt{native\_decide} completely. Table~\ref{tab:examples} summarizes the machine-checked invariants. In particular, \texttt{k5TorusMap} (uniform cyclic order $(0 \to 1 \to 3 \to 2 \to 0)$ of offsets $\{+1,+2,+4,+3\} \bmod 5$, yielding five quadrilateral faces) and \texttt{k33TorusMap} (uniform cyclic order $(0 \to 1 \to 2 \to 0)$, yielding three hexagonal faces) prove that the genus lower bounds in \texttt{k5\_no\_planar\_rotation} and \texttt{k33\_no\_planar\_rotation} are tight: both $K_5$ and $K_{3,3}$ have exact orientable genus~$1$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Map (Lean Theorem) & $n$ & $V$ & $E$ & $F$ & $C$ & $g$ \\
\midrule
$K_2$ on sphere (\texttt{k2\_sphere\_invariants}) & 2 & 2 & 1 & 1 & 1 & 0 \\
Single loop on sphere (\texttt{loop\_sphere\_invariants}) & 2 & 1 & 1 & 2 & 1 & 0 \\
Tetrahedron $K_4$ (\texttt{k4\_sphere\_invariants}) & 12 & 4 & 6 & 4 & 1 & 0 \\
Torus bouquet $aba^{-1}b^{-1}$ (\texttt{torus\_bouquet\_invariants}) & 4 & 1 & 2 & 1 & 1 & 1 \\
Disconnected $K_2 \sqcup K_2$ (\texttt{two\_k2\_invariants}) & 4 & 4 & 2 & 2 & 2 & 0 \\
$K_5$ on torus (\texttt{k5\_torus\_exact\_genus}) & 20 & 5 & 10 & 5 & 1 & 1 \\
$K_{3,3}$ on torus (\texttt{k33\_torus\_exact\_genus}) & 18 & 6 & 9 & 3 & 1 & 1 \\
\bottomrule
\end{tabular}
\caption{Machine-checked combinatorial maps in \texttt{PlanarEuler.lean}, satisfying $V + F + 2g = E + 2C$ with $2E = n$.}
\label{tab:examples}
\end{table}

\section{Lean 4 Verification and Provenance}

\texttt{PlanarEuler.lean} (3{,}249 lines, 144{,}918 bytes, namespace \texttt{PlanarEuler}) compiles under Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero imports, zero \texttt{sorry}s, zero \texttt{admit}, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} records all 30 \texttt{\#print axioms} checks captured verbatim in \texttt{anc/verification.log}: every declaration depends solely on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{not\_injective\_fin\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Unique canonical rep. & \texttt{exists\_unique\_rep} & \texttt{propext, Classical.choice, Quot.sound} \\
Class-size partition sum & \texttt{sum\_classSize\_eq\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge (same class) & \texttt{numClasses\_mergeRel\_same} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge (distinct classes) & \texttt{numClasses\_mergeRel\_diff} & \texttt{propext, Classical.choice, Quot.sound} \\
Class-count bijection inv. & \texttt{numClasses\_comp\_bij} & \texttt{propext, Classical.choice, Quot.sound} \\
FPF involution cycle count & \texttt{two\_mul\_numCycles\_fpf\_invol} & \texttt{propext, Classical.choice, Quot.sound} \\
Transposition-cycle theorem & \texttt{numCycles\_comp\_swap} & \texttt{propext, Classical.choice, Quot.sound} \\
BFS/inductive reachability & \texttt{reachK\_iff\_MapReach} & \texttt{propext, Classical.choice, Quot.sound} \\
Edge-deletion components & \texttt{InvMap.deleteEdge\_compRel\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Bridge-face lemma & \texttt{InvMap.bridge\_implies\_same\_face} & \texttt{propext, Classical.choice, Quot.sound} \\
Orientable genus existence & \texttt{InvMap.euler\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's inequality & \texttt{InvMap.euler\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler-defect evenness & \texttt{InvMap.euler\_defect\_even} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler formula with genus & \texttt{InvMap.euler\_formula\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Bridge preserves genus & \texttt{InvMap.deleteEdge\_bridge\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Cycle edge preserves genus & \texttt{InvMap.deleteEdge\_cycle\_planar\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Handle edge drops genus & \texttt{InvMap.deleteEdge\_handle\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Vertex handshaking lemma & \texttt{CombMap.vertex\_handshaking} & \texttt{propext, Classical.choice, Quot.sound} \\
Face handshaking lemma & \texttt{CombMap.face\_handshaking} & \texttt{propext, Classical.choice, Quot.sound} \\
Connected planar Euler eq. & \texttt{CombMap.euler\_formula\_planar\_connected} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality preserves genus & \texttt{CombMap.dual\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree criterion ($F=1, g=0$) & \texttt{CombMap.tree\_implies\_planar\_one\_face} & \texttt{propext, Classical.choice, Quot.sound} \\
Planar bound $E \le 3V - 6$ & \texttt{CombMap.planar\_edge\_le\_3v\_sub\_6} & \texttt{propext, Classical.choice, Quot.sound} \\
Planar bound $E \le 2V - 4$ & \texttt{CombMap.planar\_edge\_le\_2v\_sub\_4} & \texttt{propext, Classical.choice, Quot.sound} \\
Min degree $\le 5$ & \texttt{CombMap.planar\_exists\_deg\_le\_5} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-planarity of $K_5$ & \texttt{k5\_no\_planar\_rotation} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-planarity of $K_{3,3}$ & \texttt{k33\_no\_planar\_rotation} & \texttt{propext, Classical.choice, Quot.sound} \\
Torus embedding of $K_5$ & \texttt{k5\_torus\_exact\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
Torus embedding of $K_{3,3}$ & \texttt{k33\_torus\_exact\_genus} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Lean~4.37.1 kernel axiom audit of 30 key declarations in \texttt{PlanarEuler.lean} (namespace \texttt{PlanarEuler}; verbatim log in \texttt{anc/verification.log}). All 30 declarations use solely \texttt{[propext, Classical.choice, Quot.sound]}, with zero \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance (Google Gemini via Antigravity) under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full audit log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}